\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=29mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={Countable Markov chains and finitary codings with exponential tails for the Holroyd--Liggett colorings}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Prob}{\mathbb P}
\newcommand{\K}{\mathcal K}
\newcommand{\A}{\mathcal A}
\newcommand{\U}{\mathcal U}
\newcommand{\ind}{\mathbf 1}
\title{Countable Markov chains and finitary codings with exponential tails for the Holroyd--Liggett colorings}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\begin{abstract}
The one-dependent four-coloring and the two-dependent three-coloring
of Holroyd and Liggett are each a pointwise function of a stationary
countable-state Markov chain. This answers the last question in their
Open Problems~(ii). Both processes are also finitary factors of iid
with exponentially decaying coding-radius tails, disproving a conjecture
stated by Holroyd, Hutchcroft and Levy for the two critical cases.
A long alternating word is unlikely to continue alternating. Once
that extension is excluded, a short gap before a suitable three-letter
word has a unique proper filling. A uniform bound on the cost of adding
the first of those three letters lets us restart from a fixed future
law with positive probability.
\end{abstract}

\section{The two laws}

Write $\A=[q]=\{1,\ldots,q\}$. A word is proper if adjacent letters
are distinct. Set $B(\varnothing)=1$, set $B(w)=0$ for improper words,
and for nonempty proper words set
\[
 B(w)=\sum_{j=1}^{|w|}B(w^{\widehat j}),
\]
where the hat denotes deletion. For $(k,q)=(1,4)$ or $(2,3)$, let
$p=p_q$ be given on words of length $n$ by
\begin{equation}\label{eq:laws}
 p_4(w)=\frac{B(w)}{2^n(n+1)!},\qquad
 p_3(w)=\frac{2B(w)}{(n+2)!}.
\end{equation}
These are the interval probabilities of the stationary $k$-dependent
colorings of Holroyd and Liggett \cite[Lemma~9 and equations (8)--(11)]{HL}.
Write $X^{(q)}$ for the corresponding process on $\Z$. Here
$k$-dependence means that whenever two sets of sites are more than $k$
apart, the colors on one set are independent of those on the other.

\begin{theorem}\label{thm:main}
For each of the two pairs $(k,q)$ there are a countable set $S$,
a stationary Markov chain $(M_i)_{i\in\Z}$ on $S$ and a function
$h:S\to[q]$ such that $(h(M_i))_{i\in\Z}$ has law $X^{(q)}$.
\end{theorem}

A finitary coding applies a shift-equivariant measurable map to an
iid sequence. At almost every input, some finite window $[-r,r]$
determines the output at the origin for every extension of the window.
The least such $r$ is the coding radius.

\begin{corollary}\label{cor:coding}
Each $X^{(q)}$ is a finitary factor of an iid process with coding radius
$R$ satisfying $\Prob(R>n)\le C e^{-cn}$ for some $C,c>0$.
\end{corollary}

Schramm's obstruction \cite[Proposition~3]{HL} rules out finite state
spaces. Holroyd and Liggett asked whether countably many states suffice,
first for some finitely dependent coloring and then for their two examples
\cite[p.~39, Open Problems~(ii)]{HL}. Holroyd, Hutchcroft and Levy
answered the existence question in \cite[Theorem~1]{HHL}, starting at
$(1,5),(2,4),(3,3)$. Their Markov construction
\cite[\S6, Proposition~35]{HHL} uses $0<t<1$ in the Mallows model.
The laws \eqref{eq:laws} correspond to $t=1$
\cite[p.~6]{HHL}. Theorem~\ref{thm:main} answers the question about
these specific laws. Corollary~\ref{cor:coding} gives a positive answer to
\cite[\S11, Open Problems~(i), p.~41]{HHL} for both parameter pairs.
It contradicts the conjecture
in \cite[pp.~3--4 and 6]{HHL} that in either critical case a finitary
iid coding must have infinite mean radius.

Our construction keeps a one-sided law for the unobserved future.
After a fixed number of outputs we can reset this law with a probability
independent of its previous value. The outputs during the reset may
depend on that value. This distinction lets us use the reset both to
obtain a countable state space and to couple simulations started at
different times.

\section{Word identities and a boundary estimate}

A star in a word denotes summation over the letter at that position.
In particular $*^j$ leaves $j$ consecutive letters unspecified. We
record the identities
\begin{equation}\label{eq:gap}
 p(w*)=p(*w)=p(w),\qquad p(u*^k v)=p(u)p(v)
\end{equation}
for all words, including the empty word. Here is a short verification.
For a function $F$ on words put
\[
 DF(w)=\sum_{i=1}^{|w|}F(w^{\widehat i})
 -2\sum_{\substack{1\le i<|w|\\ w_i=w_{i+1}}}F(w^{\widehat i}).
\]
For $w\ne\varnothing$, $Dp(w)=(q-2)(|w|+k)p(w)$ by
\eqref{eq:laws}. For an improper word, the only possible nonzero
deletions remove one member of a single equal pair, and the correction
cancels both. Summing the recursion over a final letter gives, for
$G(w)=p(w*)$,
\[
 (q-2)(|w|+1+k)G(w)=DG(w)+(q-2)p(w)
 \qquad (|w|\ge1).
\]
Since $G(\varnothing)=1$, induction gives $G=p$, and reversal gives
left consistency. For $F(u,v)=p(u*^k v)$ with both words nonempty,
summing over the gap gives
\begin{align*}
 (q-2)(|u|+|v|+2k)F(u,v)
 &= (D_1F+D_2F)(u,v)\\
 &\quad +[qk-2(k+1)]p(u*^{k-1}v).
\end{align*}
Each deletion in the gap has $q$ possible deleted letters, and each
of its $k+1$ incident edges contributes one equality correction.
The bracket vanishes. The product $p(u)p(v)$ satisfies the same
recursion, so induction from the empty-word cases proves \eqref{eq:gap}.

\begin{lemma}\label{lem:boundary}
For distinct letters $a,b,c$ and every word $z$,
\[
 6B(abcz)\ge (|z|+4)B(bcz).
\]
Consequently $p(abcz)\ge p(bcz)/12$ in both cases.
\end{lemma}

\begin{proof}
We first establish two upper bounds. For arbitrary $a,d,u$, with
$N=|u|+2$, they are
\begin{align}
 B(au)&\le (N-1)B(u),\label{eq:one}\\
 3B(adu)&\le 2N(N-1)B(u)+NB(au).\label{eq:two}
\end{align}
An improper word on the left is harmless. For \eqref{eq:one}, delete
the first letter to get $B(u)$ and use induction on all other deletions
to get at most $|u|B(u)$ when $u$ is nonempty. The empty case is immediate.
For \eqref{eq:two}, $B(ad)\le2$ gives the base case. If $adu$ is proper
and $u$ is nonempty, induction on deletions in $u$ gives
\begin{align*}
 3B(adu)&\le 3B(du)+3B(au)+2(N-1)(N-2)B(u)\\
 &\quad +(N-1)\sum_i B(a u^{\widehat i}).
\end{align*}
If $u$ starts with $a$, the sum is $B(u)$ since only the first deletion
can contribute. Now $B(au)=0$ and \eqref{eq:one} gives \eqref{eq:two}.
Otherwise the sum is $B(au)-B(u)$, leaving
\[
 (N-1)(2N-5)B(u)+3B(du)+(N+2)B(au).
\]
Use \eqref{eq:one} on $3B(du)+2B(au)$ to conclude.

An injection of alphabets preserves $B$ by the recursion, so we may
prove the lower bound with four available colors. Write $m=|z|$.
Clearing denominators in $p_4(a*z)=p_4(a)p_4(z)$ gives
\begin{equation}\label{eq:four}
 \sum_{j=1}^4 B(ajz)=(m+2)(m+3)B(z).
\end{equation}
Proceed by induction on $m$. For $m=0$ we have $B(abc)=6$ and
$B(bc)=2$. Suppose $m>0$ and $bcz$ is proper. We claim
\begin{equation}\label{eq:pair}
 6[B(abz)+B(acz)]\ge (m+3)[B(bz)+B(cz)].
\end{equation}
If $z$ starts with a letter other than $a$, apply induction to each
term whose right-hand word is proper. If $z$ starts with $a$, let $d$
be the fourth color. In \eqref{eq:four} the $j=a$ term vanishes,
and by \eqref{eq:two} the $j=d$ term is at most
$2(m+2)(m+1)B(z)/3$ since $B(az)=0$. Thus the left side of
\eqref{eq:pair} is at least $2(m+2)(m+7)B(z)$ and the right side at
most $2(m+3)(m+1)B(z)$ by \eqref{eq:one}.

Apply induction also to each deletion in $z$. Together with
\eqref{eq:pair} these terms account for every deletion in $bcz$.
Deleting $a$ gives another $6B(bcz)$, hence
$6B(abcz)\ge(m+9)B(bcz)$ in this step.
The probability bound follows by \eqref{eq:laws}, with factors
$1/12$ and $(m+4)/(6(m+5))$, respectively.
\end{proof}

\section{A common law after a block}

Let $\K$ consist of the laws $x$ on one-sided proper words of infinite
length whose prefix probabilities satisfy
\begin{equation}\label{eq:K}
 x(u*^k v)=x(u)p(v)\quad\text{for all finite words }u,v.
\end{equation}
In particular $x(*^k v)=p(v)$. We use $p$ also for its one-sided
law, which belongs to $\K$ by \eqref{eq:gap}. After observing any
prefix $u$ with $x(u)>0$, the law $w\mapsto x(uw)/x(u)$ again belongs
to $\K$, by applying \eqref{eq:K} with the prefix extended on the left
by $u$.

\begin{lemma}\label{lem:reset}
There are an integer $L\ge k$, a number $0<\rho<1$, a law $r\in\K$
and a choice of $g(x)\in\A^L$ for every $x\in\K$ such that
\begin{equation}\label{eq:minor}
 x(g(x)w)\ge \rho r(w)\quad\text{for every finite word }w.
\end{equation}
\end{lemma}

\begin{proof}
Let $f=1(21)^{250}$, of length $n=501$. An alternating word of
length $m\ge1$ has building number $2^{m-1}$, since for $m\ge2$
only the two endpoint deletions contribute. Thus the ratio $p(f2)/p(f)$
is $1/(n+2)$ for four colors and $2/(n+3)$ for three, in either case
at most $1/216$. Choose $b\in\A^k$ maximizing $x(bf)$, breaking ties
lexicographically. By \eqref{eq:K} and $q^k\le9$,
\[
 x(bf)\ge p(f)/9,\qquad x(bf2)\le p(f2).
\]
Choose the words $A,d$ by
\[
 \begin{array}{c|cc}
 (k,q)& A & d\\ \hline
 (1,4)& 4 & 312\\
 (2,3)& 31 & 231
 \end{array}
\]
and put $v=dw$. Among proper fillings of the $k$ free sites in
$bf*^k v$, the only possible filling whose first letter differs from
$2$ is $A$. Indeed the gap follows a $1$. In the four-color case
it precedes a $3$, leaving only $4$ if $2$ is excluded. In the
three-color case the first site must then be $3$ and the second lies
between $3$ and $2$.

Write $v'$ for $v$ without its first letter. The mass with first gap
letter $2$ is bounded by $x(bf2*^k v')$, since we may also free the
first letter of $v$. By \eqref{eq:K} and Lemma~\ref{lem:boundary},
\begin{align*}
 x(bfAv)&\ge x(bf)p(v)-x(bf2)p(v')\\
 &\ge p(f)p(v)\left(\frac19-\frac{12}{216}\right)
 =p(f)p(v)/18 .
\end{align*}
Here $p(v')\le12p(v)$ because the three letters of $d$ are distinct.
Take $g(x)=bfAd$, $L=n+2k+3$, $\rho=p(f)p(d)/18$ and
$r(w)=p(dw)/p(d)$. Both fixed words $f,d$ are proper and hence have
positive probability. The conditional law $r$ is in $\K$.
\end{proof}

Put $\U=\A^L$. For $x\in\K$ and $u\in\U$ define
\[
 D_{x,u}(w)=x(uw)-\rho\ind_{\{u=g(x)\}}r(w),\qquad
 a_x(u)=D_{x,u}(\varnothing).
\]
These differences are nonnegative by \eqref{eq:minor}. They are
consistent under summation over a final letter and vanish on improper
$w$. By linearity, \eqref{eq:K} gives
$D_{x,u}(v*^k w)=D_{x,u}(v)p(w)$. Thus, for
$a_x(u)>0$, the normalized prefix probabilities
$y_{x,u}(w)=D_{x,u}(w)/a_x(u)$ give a law in $\K$. When $a_x(u)=0$,
consistency and nonnegativity give $D_{x,u}\equiv0$ and we set
$y_{x,u}=r$. In particular
\begin{equation}\label{eq:split}
 x(uw)=\rho\ind_{\{u=g(x)\}}r(w)+a_x(u)y_{x,u}(w),
 \qquad \sum_{u\in\U}a_x(u)=1-\rho .
\end{equation}
We call the first alternative a success. On success we emit $g(x)$
and continue from $r$. On failure we sample $u$ with probabilities
$a_x(u)/(1-\rho)$, emit $u$ and continue from $y_{x,u}$. The success
coin can therefore be tossed before inspecting $x$.

\section{A stationary countable chain}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $H$ be the countable set of all finite lists of blocks from $\U$,
including the empty list $o$. Write $su$ for appending $u$ to $s$.
Assign laws recursively by
\[
 x_o=r,\qquad x_{su}=y_{x_s,u}.
\]
The list records the failed blocks since the last success. Let
$T(s,u,t)$ be the probability of emitting $u$ and moving from $s$ to
$t$ in one step, given by
\[
 T(s,u,t)=\rho\ind_{\{u=g(x_s),\,t=o\}}
           +a_{x_s}(u)\ind_{\{t=su\}}.
\]
The marginal kernel $P(s,t)=\sum_u T(s,u,t)$ has rows
$\rho\delta_o+(1-\rho)Q(s,\cdot)$, where $Q$ appends a block according
to the conditional failure probabilities. Hence
\[
 \pi=\sum_{j\ge0}\rho(1-\rho)^j\delta_o Q^j
\]
is a probability distribution and
$\pi P=\rho\delta_o+(1-\rho)\pi Q=\pi$.

By \eqref{eq:split}, $x_s(uw)=\sum_t T(s,u,t)x_t(w)$.
Induction gives law $x_s$ for the output starting at $s$, first for
whole blocks and then by marginalization for every prefix. Furthermore
\[
 \sum_t P(s,t)x_t(w)=\sum_{u\in\U} x_s(uw)=x_s(*^L w)=p(w).
\]
The last equality follows from \eqref{eq:K} by summing over the first
$L-k$ letters. Averaging in $s$ and using $\pi P=\pi$ shows that
$\sum_s\pi(s)x_s(w)=p(w)$.

Use the single-site state space
$S=\U\times H\times\{1,\ldots,L\}$. At $(u,t,i)$ output
$h(u,t,i)=u_i$. If $i<L$, move to $(u,t,i+1)$ deterministically.
At $i=L$ move to $(v,z,1)$ with probability $T(t,v,z)$. Put
\[
 \mu(u,t,i)=\frac1L\sum_s\pi(s)T(s,u,t).
\]
This has total mass one. Invariance is immediate at phases $i>1$,
and at phase one it follows from
$\sum_u\mu(u,t,L)=\pi(t)/L$.
The invariant law and transition matrix define a two-sided stationary
Markov chain by the consistent finite-interval path probabilities.
Conditional on phase one, the output from that site forward has the
mixture law just computed. Conditional on phase $i$, it has the same
law with the first $i-1$ letters dropped, since the conditional law of
$(u,t)$ is independent of phase. Left consistency in \eqref{eq:gap}
keeps all word probabilities unchanged. These probabilities on intervals
determine the entire process law.
\end{proof}

\section{Finitary coding with an exponential tail}

\begin{proof}[Proof of Corollary~\ref{cor:coding}]
To dispense with a global choice of phase, we intersperse the block
steps with one-letter steps. At each site $j\in\Z$ take three independent
inputs, a fair bit $B_j$, a Bernoulli variable $C_j$ of mean $\rho$
and a uniform random variable $U_j$ on $[0,1]$, independently across
sites. Mark the interval $[j,j+L-1]$ whenever its bits spell
$10^{L-1}$. These intervals are disjoint. Make each uncovered site a
singleton to obtain a partition into consecutive pieces.

At a marked interval starting at $j$, use the rule \eqref{eq:split}
with success if $C_j=1$ and with $U_j$ for sampling on failure.
At a singleton $j$, use $U_j$ to emit a letter $a$ with probability
$x(a)$ and update the law to $w\mapsto x(aw)/x(a)$. This stays in
$\K$. Use fixed lexicographic order for every discrete sample, choosing
only positive-mass outcomes even at the endpoints of the uniform range.
All operations are measurable, since the choices use finitely many
prefix probabilities and each updated prefix probability is a measurable
function of the preceding ones.

First fix the entire bit layer and a deterministic starting site $-N$.
Ignore any marked interval crossing this left boundary from the left,
using singletons for its remaining sites. Start from $p$ at $-N$.
For this fixed partition the output from $-N$ has law $p$. Indeed,
for any initial $x\in\K$ and any finite number of pieces the joint word
has the corresponding prefix probabilities of $x$ by induction, using
\eqref{eq:split} or the one-letter conditional probability identity at
the first piece. The unused coins and uniforms remain independent.
Marginalization handles partial final pieces, and left consistency
gives the prescribed probabilities on every interval to the right of
the starting site.

For each requested coordinate $i$, find the latest marked interval
ending strictly before $i$ whose success coin is one. Start immediately
after this interval with law $r$ and run the rule through the piece
containing $i$. Output its letter at $i$. If there is no such interval,
output the fixed letter $1$ at this coordinate. This defines a
shift-equivariant map. Almost surely every coordinate has such an
interval, since disjoint windows of length $L$ to its left are
independent trials with success probability $\eta=2^{-L}\rho>0$.
For all sufficiently large $N$, the simulation from $-N$ includes
that entire successful interval and has law parameter $r$ at its end,
whatever it emitted there. The two simulations then agree at $i$.
Thus on each fixed finite interval the outputs stabilize almost surely.
Passing to the limit in the finite-start word probabilities proves the
claimed law.

Finally, if the successful interval used for site $0$ starts at $j$,
the inputs on $[j,L-1]$ suffice for every extension of those inputs.
They certify the success, determine all subsequent piece starts
through $0$, and supply every required random choice. No earlier mark
can overlap the certified interval. In particular a symmetric coding
radius can be taken as $\max\{-j,L-1\}$. For $n\ge L$,
\[
 \Prob(R>n)\le (1-\eta)^{\lfloor n/L\rfloor}
\]
by testing disjoint windows in $[-n,-1]$. This proves the exponential
bound.
\end{proof}

\section*{Scope of the formalization}
The accompanying Lean~4 project treats Theorem~\ref{thm:main} in its
countable matrix formulation. The entry point
\texttt{CountableColors.holroyd\_liggett} concerns a row-stochastic
kernel on a countable space, an invariant probability distribution and
an output map giving \eqref{eq:laws} for every finite word in both cases.
The passage to a two-sided process by extension and the finitary coding
in Corollary~\ref{cor:coding} are given here in ordinary mathematical prose.

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed all proofs, wrote the manuscript
and the Lean code, and conducted the internal reviews.
There has been no independent human verification.

\end{document}